\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diam}{diam}
\title{Absolute-Sum Closure of Diagonals with Finite Joint Spectrum}
\author{requirebuzz}
\date{Private prepublication draft}
\begin{document}
\maketitle
\begin{abstract}
We characterize the absolute-sum closure of the simultaneous diagonals of a commuting self-adjoint tuple with finite joint spectrum and infinite multiplicities at the vertices of its spectral polytope. The criterion uses finite Gram matrices and allows prescribed finite or infinite multiplicities away from the vertices. We obtain an exact criterion when each active face has a sufficiently large subsequence already lying on the face, including all finite-valued diagonals. For polygons with only vertices in the spectrum, an equivalent test uses positive matrix truncations and cubic inequalities. In a triangle we exhibit an approximable non-diagonal and, separately, a sequence whose real one-dimensional projections are all diagonals but which is not approximable in absolute sum.
\end{abstract}

\section{Setup and preliminaries}
Let $X=\{\lambda_1,\ldots,\lambda_q\}\subset\RR^a$ be finite and set $P=\operatorname{conv}X$. A diagonal is a sequence $d=(d_n)$ obtained from orthogonal projections $P_i$ summing to the identity on $\ell^2$, by
$d_n=\sum_i\lambda_i\langle P_ie_n,e_n\rangle$, with specified ranks $m_i$. Each vertex has infinite rank, and other ranks are arbitrary positive integers or infinity. Equivalently these are the simultaneous diagonals in a common orthonormal basis of a fixed commuting self-adjoint tuple with these spectral data. For planar data one can instead use a normal operator. Absolute-sum approximation means that $\sum_n\|d_n-d'_n\|$ can be made arbitrarily small for such diagonals $d'$. The sequences themselves need not be summable.

A point outside $P$ prevents approximation. A singleton $P$ is immediate. For each proper face $F$ choose a nonnegative affine exposing function vanishing precisely on $F$ and of gradient norm one in $\operatorname{aff}P$. There is a common finite $M$ such that, for $y\in F$ and $x=\sum_i t_i\lambda_i$ a convex combination,
\begin{equation}\label{face}
\sum_{\lambda_i\notin F}t_i\le M\|x-y\|.
\end{equation}
Indeed divide the affine function at $x$ by its minimum strictly positive value on $X\setminus F$. We use this inequality freely also for $F=P$, where the sum is zero. Our realization step uses the joint essential numerical range theorem of M\"uller--Tomilov \cite[Theorem 1.1 and Corollary 4.2]{MT}: an interior sequence with divergent sum of distances to the boundary of the essential joint numerical range is a diagonal. We apply it in the affine span of the relevant face, and it also applies to noncommuting self-adjoint compressions.

\section{Face allocation and the general test}
Initially put $y_n=d_n$ and assign each row to the unique face containing $y_n$ in its relative interior, allowing the full polytope. Process positive-dimensional faces in descending dimension. If the sum of the distances of their assigned $y_n$ to the relative boundary is infinite, declare the face active and freeze its rows. Otherwise move every such $y_n$ to a nearest point on the relative boundary and reassign it. Resolve ties by a fixed choice. Freeze rows arriving at vertices. There are finitely many faces, so the total displacement is finite. Denote final faces by $F_n$, let $\mathcal F$ consist of active faces and vertices, and set $\tau_k=\sum_{n>k}\|d_n-y_n\|\to0$. 

\begin{theorem}\label{general}
The diagonal $d$ is approximable in absolute sum exactly when the following tests pass.
\begin{enumerate}
\item An infinite-multiplicity label contained in no active face must be a vertex with infinitely many rows assigned to its singleton face.
\item For each integer $b\ge1$ there is a positive semidefinite Gram matrix for symbols $w e_n$ with $n\le b$ and words $w$ of length at most $b$ in letters $P_i$ and $R_F$ ($F\in\mathcal F$), satisfying the relations listed below.
\end{enumerate}
Approximants can preserve any finite set of coordinates exactly. If for each active face the sum of relative boundary distances already diverges on rows with $d_n=y_n$, the same conditions characterize exact realizability. This includes all finite-valued sequences.
\end{theorem}

The relations are as follows. The $e_n$ are orthonormal,
$R_Fe_n=\mathbf 1_{F_n=F}e_n$ and $\sum_i\lambda_i\|P_ie_n\|^2=d_n$. A vector equality means squared norm of the difference zero. Letters act by left-prepending. For either family $(D_s)=(P_i)$ or $(R_F)$, require $\sum_s D_s v=v$ and $\langle D_s v,D_t w\rangle=0$ if $s\ne t$, for all word vectors $v,w$ of length at most $b-1$. For finite $m_i$, the Gram matrix of the $P_i v$ thus available has rank at most $m_i$. If that label is on no active face, require in addition $m_i-\sum_{n\le k}\|P_ie_n\|^2\le M\tau_k$ for every $k\le b$. Finally, with the inner product linear in its first argument, for all $k\le b$, $\lambda_i\notin F$, and each word vector $v$ of length at most $b-2$, require
\begin{equation}\label{tail}
\left\|P_iR_Fv-
\sum_{\substack{n\le k\\F_n=F}}\langle v,e_n\rangle P_ie_n\right\|^2
\le M\tau_k .
\end{equation}
These are finite semialgebraic tests, not necessarily linear semidefinite programs. There is no bound here on the number of tests needed.

\begin{proof}
For an actual approximant $d'$ let $R_F$ be the coordinate projection of the assigned rows. For $\lambda_i\notin F$, the squared Hilbert--Schmidt norm of $P_i$ restricted to the tail rows assigned to $F$ is at most $M(\tau_k+\sum_n\|d'_n-d_n\|)$ by \eqref{face}; this yields \eqref{tail} with the same error because word vectors have norm at most one. For a finite label outside all active faces the same estimate controls its entire tail trace, because it belongs to no assigned face. For an infinite inactive label, if it were not a vertex, or had only finitely many singleton rows, its trace would be finite by the same estimate, a contradiction. For fixed $b$, all Gram entries are bounded in modulus by one. Take limits of approximants of error tending to zero, noting that finite-rank bounds are closed.

Conversely extract a diagonal subsequence of Gram matrices, and realize the resulting infinite Gram matrix by quotienting its null space and completing. On finite linear combinations of word vectors, the two families separately satisfy $\sum_s\|D_s v\|^2=\|v\|^2$ by orthogonality and the sum rule. They therefore descend and extend as contractions. Their ranges are orthogonal and sum to the identity, hence they are orthogonal projection partitions. The finite rank upper bounds persist. Let $H$ be the closed span of the coordinate vectors $e_n$. It is reduced by each $R_F$, and its orthogonal complement is $\bigoplus_F J_F$, $J_F=R_F H^\perp$. Letting $k\to\infty$ in \eqref{tail}, first on word vectors and then by density, shows that $P_iJ_F=0$ if $\lambda_i\notin F$. A singleton $J_F$ is thus a pure joint eigenspace, reducing every projection; remove it without changing the prescribed coordinates. Inactive finite labels have exactly their ranks by the trace lower bounds, and inactive infinite labels have infinite ranks by condition (1) and \eqref{face}.

For each active face, add infinite pure spaces at its vertices. Assign each missing nonvertex rank, finite or infinite, to one active face containing the label; add the required pure space there. This produces the specified ranks. Choose a set $I_F$ of assigned rows still having divergent boundary-distance sum, avoiding prescribed finite coordinates, with $\sum_F\sum_{n\in I_F}\|d_n-y_n\|$ arbitrarily small. Such sets may be taken from tails. Combine $\ell^2(I_F)$, $J_F$ and this face's added spaces into $W_F$. Compress the projections to $W_F$ and temporarily relabel every off-face $\lambda_i$ by a fixed point of $F$. All numerical values of the resulting tuple are in $F$ because its positive compressions sum to the identity. Its joint essential numerical range is all of $F$ by using the infinite pure vertex spaces: any convex combination is realized on an orthonormal sequence formed by combinations of different vertex basis vectors. The diagonal theorem supplies a basis indexed by $I_F$ with values $y_n$. Undoing the temporary relabeling costs at most $\diam(P)$ times the sum of off-face compressed traces, which is at most $M\sum_{n\in I_F}\|d_n-y_n\|$ by \eqref{face}; both $J_F$ and the added pure spaces contribute zero. The new bases together with untouched coordinates span the whole space. The total error is at most $(1+M\diam(P))\sum_F\sum_{n\in I_F}\|d_n-y_n\|$. If each divergent set can be chosen from $d_n=y_n$, the error is zero. In a finite-valued sequence, each infinitely repeated value freezes in its original face (including vertices); only finitely many rows can move. This proves all assertions.
\end{proof}

\section{An explicit polygon test}
Now suppose $P\subset\RR^2$ is a nondegenerate polygon and $X$ consists only of its $q\ge3$ vertices, all of infinite multiplicity. If $\sum_n\dist(d_n,\partial P)=\infty$, exact realization follows from the diagonal theorem. Indeed reserve infinitely many pure vectors at each vertex while using fresh vectors at the two endpoints to realize each boundary row orthogonally in advance. The compression on their orthogonal complement has essential numerical range $P$, and the interior rows have divergent boundary-distance sum. Otherwise first project the rows to nearest boundary points, then declare an edge active if its arriving rows have divergent sum of distances to its endpoints. Move the rows of an inactive edge to its nearest endpoint. Denote the final points by $y_n$, assigned faces by $s_n$, active edge set by $\mathcal E$, and $r_k=(M\sum_{n>k}\|d_n-y_n\|)^{1/2}$. Let condition (R) mean that each vertex not incident to an active edge has infinitely many singleton rows.

\begin{theorem}\label{polygon}
In the finite boundary-distance-sum case, the following are equivalent:
\begin{enumerate}
\item Absolute-sum approximation.
\item (R), and for every $m$ there exist $m$-by-$m$ positive semidefinite matrices $A_i$ summing to $I$ with $\sum_i\lambda_i(A_i)_{nn}=d_n$ for $n\le m$. For every $k\le m$, write $a_i$ for their leading $k$-by-$k$ compressions. Then each of
\[
[a_i,a_j],\qquad a_i a_j\ (i\ne j,\ ij\notin\mathcal E),\qquad
a_l a_i a_j\ (l,i,j\text{ all distinct})
\]
has operator norm at most $4q^2 r_k$.
\item (R), and $d$ is the diagonal of a normal operator whose spectrum is contained in the union of vertices and active closed edges.
\end{enumerate}
In particular the tests also characterize exact realization if the active edges have divergent subsequences of rows already lying on those edges. This holds in the Arveson class $\sum_n\dist(d_n,X)<\infty$ (where no edges are active).
\end{theorem}

\begin{proof}
For an approximant and fixed $k$, split the space into the first $k$ coordinates and tail coordinate groups $T_s$ by assigned faces. Write $a_i,B_{i,s},C_{i,ts}$ for the leading, leading-to-tail in block matrix position $(H,T_s)$, and tail blocks of its spectral projection. Set $u^2=M\sum_{n>k}\|d'_n-y_n\|$. For $i\notin s$, $\|P_i|_{T_s}\|_{\rm HS}\le u$, so blocks associated with its row or column $T_s$ have norm at most $u$. For $s\ne t$ the faces have at most one common vertex. Since $\sum_i C_{i,ts}=0$, every off-diagonal $C_{i,ts}$ has norm at most $qu$. An inactive pair has
$a_i a_j=-\sum_s B_{i,s}B_{j,s}^*$ of norm at most $2qu$ because there are at most $2q$ faces and one factor is small in each term. For an active pair $e=ij$, the same identity and $\sum_i B_{i,e}=0$ show that $a_i a_j$ is within $3qu$ of $B_{i,e}B_{i,e}^*$. Thus the commutator bound is $6qu$. If $l\notin\{i,j\}$, then $a_lB_{i,e}=-\sum_t B_{l,t}C_{i,te}$ has norm at most $(1+2q^2)u$, by separating $t=e$ and the off-diagonal terms. Bounding the other faces as before gives the triple-product estimate $(1+2q^2+2q)u$. All bounds are at most $4q^2u$. Condition (R) follows from \eqref{face} by the trace argument. For fixed $m$, pass to a compactness limit of leading $m$-by-$m$ compressions as error tends to zero. This proves (2).

Conversely a diagonal subsequence of the matrix entries gives positive contractions $A_i$ on $\ell^2$, still summing to the identity and having the requested weighted diagonal. Each fixed finite leading block keeps the estimates. Letting $k\to\infty$, the zero-extended compressions converge strongly, as do their products by the uniform bound. Hence the $A_i$ commute, nonedge pair products vanish, and all distinct triple products vanish. Joint spectral calculus shows that positive joint weights either occupy a single vertex or occupy the two endpoints of an active edge. Thus $\sum_i\lambda_i A_i$ gives (3).

For (3) use the edge barycentric weights as functions in the spectral calculus. At each isolated vertex this constructs a projection of infinite rank by (R) and \eqref{face}. On the spectral subspace of the relative interior of an active edge $ij$ the weights are $T,I-T$. Add a copy of this subspace and use
\[
P_i=\begin{pmatrix}
T&\sqrt{T(I-T)}\\
\sqrt{T(I-T)}&I-T
\end{pmatrix},\qquad P_j=I-P_i .
\]
Use zero for other labels there, keep vertex subspaces, and add infinite pure spaces for both endpoints of each active edge. The old coordinates have the same diagonal. For edge $e$, choose assigned rows $I_e$ of divergent endpoint-distance sum, avoiding prescribed rows and with arbitrarily small total displacement. Join their coordinate space with the copy and pure spaces for $e$. The compression of $P_i$ there has essential numerical range $[0,1]$; realize the endpoint-$i$ weights by its diagonal theorem. The off-edge compressed trace is unchanged and bounded by \eqref{face}. Any missing weight intended for $j$ therefore alters each value by at most $\diam(P)$ times the off-edge weight. The total error bound and the exact case are as in Theorem~\ref{general}. In the vertex-summable case, the distance from an assigned point on an edge to its nearer endpoint is bounded by a constant times the original distance to $X$ (the boundary projection moves at most that distance, and a finite polygon has uniformly positive angle separations). Thus no edge is active.
\end{proof}

\section{Two separations on a triangle}
Use unique barycentric coordinates. First take infinitely many pure third-vertex rows, one row $f_0$ of weights $(1/2,1/2,0)$, and pairs $f_{j,\pm}$ for $j\ge1$. Put $g_j=(f_{j,+}+f_{j,-})/\sqrt2$ and $h_j=(f_{j,+}-f_{j,-})/\sqrt2$. On the pair space $K$ write $b_j=2^{-j/2}$, $u=\sum_j b_jg_j$, $Q=I-uu^*$. Let $W$ be diagonal in the pair basis with entries $\pm 2^{-j}$ and let $S$ be the positive spectral projection of $T=QWQ|_{QK}$, zero on $u$. The pair rows are defined by the diagonals of $S,Q-S,uu^*$.

In the $g,h$ basis, $W$ has zero diagonal blocks and off-diagonal $L=\operatorname{diag}(2^{-j})$. The map $B=L|_{b^\perp}$ is injective with dense range: a vector perpendicular to its range would satisfy $Ly\in\CC b$, forcing $y=0$ because $(b_j 2^j)$ is not square summable. Its polar map, extended by zero on $b$, is a coisometry $U$ of index one. Thus $T$ has zero kernel and $S$ is
$\tfrac12\left(\begin{smallmatrix}I-bb^*&U^*\\U&I\end{smallmatrix}\right)$.
The pair weights are
\[
p_1(j,\pm)=\tfrac14(2-b_j^2\pm 2\operatorname{Re}U_{jj}),\qquad
p_2(j,\pm)=p_1(j,\mp),\qquad p_3(j,\pm)=b_j^2/2.
\]
Since $|U_{jj}|\le\sqrt{1-b_j^2}<1-b_j^2/2$, they are strictly interior. If the sum of the smaller of $p_1,p_2$ on these rows were finite, then $\sum_j(1-|\operatorname{Re}U_{jj}|)<\infty$. The diagonal unitary of signs of $\operatorname{Re}U_{jj}$ (taking sign one at zero) would differ from $U$ by a Hilbert--Schmidt operator, since the squared column norms of that difference are $2-b_j^2-2|\operatorname{Re}U_{jj}|$. This contradicts the Fredholm index. Moving $p_3$ to the second weight yields a summably close sequence on edge $12$ of divergent endpoint-distance sum. Other edges cannot be active: for a distinct edge, the distance to edge $12$ controls distance to its shared endpoint up to a fixed constant, and the assigned nearest-boundary points are summably close to the chosen edge-$12$ sequence. It follows that $12$ is active. The pure third rows, the pair projection partition, and the midpoint on $f_0$ give condition (3) of Theorem~\ref{polygon}, so this sequence is approximable.

For exact realization remove the pure third-vertex rows, which are reducing. The third projection on what remains has trace one and hence rank one, and diagonal phases make it $uu^*$, zero on $f_0$. The first projection is then a projection $R$ on $QK\oplus\CC f_0$, with
$\tr(R(T\oplus0))=\tr(ST)=\tr(T_+)$ by equality of its given diagonal against the trace-class diagonal weight $W$ extended by zero. Equality implies expectation one on each positive eigenvector and zero on each negative eigenvector of $T$; this follows by summing nonnegative trace deficits, and those expectations force membership in the corresponding range or kernel of $R$. Since $T$ has zero kernel on $QK$, that space reduces $R$. Its remaining rank-one-space diagonal is zero or one, contradicting the prescribed $1/2$ on $f_0$.

For the second separation, start with the barycenter, then use cyclic permutations of $(\varepsilon_n,(1-\varepsilon_n)/2,(1-\varepsilon_n)/2)$ in period three, where $\varepsilon_n=10^{-8}2^{-n}$. Every nonconstant real affine projection maps at least one edge midpoint strictly inside the projected interval. The corresponding subsequence therefore has divergent interval boundary-distance sum, so its full projected sequence is a diagonal by \cite{MT}. In the triangle itself apply the triple-product bound to the first-row compression and group the tail by the edge opposite its small weight. In that proof $u^2$ can be taken to be the actual total off-face weight instead of its exposing-function bound. Under absolute-sum approximation the barycentric weights converge in absolute sum, since they are affine. The limit $u^2=10^{-8}$ would require $1/27\le 4\cdot 3^2\cdot10^{-4}$, which is false. This proves non-approximation.

\section{A finite normal-matrix criterion in the vertex-summable case}
Suppose $\sum_n\dist(d_n,X)<\infty$. For nearest vertices $v_n$ put $\tau_m=\sum_{n>m}\|d_n-v_n\|$ and let $M_0$ be the exposing bound for the vertices. By a common translation put $L_0=\max_i\|\lambda_i\|$. Assume each $v_n=\lambda_i$ occurs infinitely often (otherwise exact realization and approximation are impossible by the trace bound). Let $D_m$ be the minimum absolute-sum error from the first $m$ target entries to a size-$m$ normal diagonal with spectrum contained in $X$. Then exact realization is equivalent to either
\[
D_m\le4M_0L_0(1+q(1+\sqrt q))\tau_m\quad\text{for all }m,
\qquad\text{or}\qquad \liminf_m D_m=0.
\]
For necessity let $A_i$ be the leading compressions of an exact projection partition. Counting squared off-diagonal entries across the truncation gives
$\delta=\sum_i\tr(A_i-A_i^2)\le\sum_{n>m,i}p_{ni}(1-p_{ni})\le2M_0\tau_m$.
Select the largest $m$ eigenvalues across all $A_i$ and form the corresponding projections $Q_i$. The sum of those selected eigenvalues is at least the sum of the squares of all eigenvalues: the latter uses fractional weights equal to their values, which sum to $m$. Thus $\sum_i\|A_i-Q_i\|_1\le2\delta$. Arrange orthonormal bases for each $Q_i$ into the columns of a square matrix $V$, writing $VE_iV^*=Q_i$ with coordinate projections $E_i$. Extend the polar factor to a unitary $U$. On singular values, $|s-1|\le |s^2-1|$ gives $\|V-U\|_1\le\|VV^*-I\|_1\le2\delta$ and $\|V\|\le\sqrt q$. Thus $\sum_i\|Q_i-UE_iU^*\|_1\le 2q(1+\sqrt q)\delta$. Summed absolute diagonal differences are at most the trace norm; multiplying by $L_0$ gives the bound. Conversely append the nearest-vertex tail to a sequence of finite minimizers with errors tending to zero. All prescribed infinite multiplicities hold, and the resulting absolute-sum approximation is exact by Theorem~\ref{polygon}.

\medskip
The general exact diagonal problem outside our stated face hypothesis is not settled here. In particular we do not reduce the finite tests to a bounded number, or assert that the index obstruction alone is sufficient. Relevant precedents are Arveson's obstruction \cite{Arv}, the norm-closure Schur--Horn problem \cite{KS}, and the simultaneous diagonal results of \cite{MR}.

\noindent AI tools used: ChatGPT
\end{document}